\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amssymb,booktabs,etoolbox,needspace}
\usepackage[hmargin=23mm,top=22mm,bottom=22mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title[Strongly antimagic biregular graphs]{Strongly antimagic biregular bipartite graphs}
\author{Yunfei Li}
\newcommand{\authoraffiliation}{School of Accounting and Finance, Xiamen University Tan Kah Kee College\par Zhangzhou 363105, Fujian, China}
\makeatletter
\patchcmd{\@settitle}{\uppercasenonmath\@title}{}{}{}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\authors}{}{}
\patchcmd{\section}{\scshape}{\bfseries}{}{}
\patchcmd{\abstract}{\scshape\abstractname}{\bfseries\abstractname}{}{}
\let\printamsauthors\@setauthors
\renewcommand{\@setauthors}{%
  \printamsauthors
  \par\smallskip
  {\centering\normalfont\footnotesize\authoraffiliation\par}%
}
\makeatother
\thanks{Corresponding author: Yunfei Li. Email: \href{mailto:yunfeilitkk@126.com}{\nolinkurl{yunfeilitkk@126.com}}.}
\hypersetup{pdftitle={Strongly antimagic biregular bipartite graphs},pdfauthor={Yunfei Li}}

\begin{document}
\begin{abstract}
A strongly antimagic labeling of a graph $G$ of size $m$ is a bijection
from $E(G)$ to $[1,m]$ such that all vertex sums are distinct and the
vertex sum of $u$ is less than that of $v$ whenever $d_G(u)<d_G(v)$.
We show that every $(s,t)$-biregular bipartite graph with $2\le s\le t$
is strongly antimagic, without assuming connectivity.
\end{abstract}

\maketitle

{\small \noindent\textbf{Keywords:} Antimagic labeling; Biregular bipartite graph; Edge-coloring; Trail decomposition.
}

\section{Introduction}

All graphs considered are simple, undirected and finite, except for
auxiliary multigraphs, which are loopless unless otherwise stated.
For integers $a\le b$, let $[a,b]=\{a,a+1,\ldots,b\}$ and let
$[b]=[1,b]$ for $b\ge1$, with $[0]=\varnothing$.
For a graph $G$ of size $m$, a bijection $\ell:E(G)\to[m]$ is an
\emph{antimagic labeling} if the vertex sums
$s_\ell(v)=\sum_{e\ni v}\ell(e)$, $v\in V(G)$, are pairwise distinct.
An antimagic labeling is \emph{strongly antimagic} if
$s_\ell(u)<s_\ell(v)$ whenever $d_G(u)<d_G(v)$.
A graph admitting such a labeling is called (strongly) antimagic.

Hartsfield and Ringel~\cite{HR} conjectured that every connected graph
with at least three vertices is antimagic. Chang et al.~\cite[Question~1]{CCLP}
asked whether every antimagic graph is strongly antimagic.
A bipartite graph with parts $X,Y$ is $(s,t)$-biregular if all vertices
in $X$ have degree $s$ and all vertices in $Y$ have degree $t$.
Cranston~\cite{Cranston} proved that every regular bipartite graph of
degree at least two is antimagic.
Deng and Li~\cite{DL} studied $(2,k)$-biregular graphs and showed that
$(s,ps)$-biregular graphs ($s\ge3$, $p\ge2$) and $(s,t)$-biregular graphs
($s\ge3$, $t>s^2$) are antimagic. Their proofs of Theorems~9 and~10
also separate the vertex sums of different degrees.
Yu~\cite{Yu} proved antimagicness when $t\ge s+2$ and at least one of
$s,t$ is odd. Deng~\cite{Deng} completed the case $3\le s<t$, proving
more generally that a bipartite graph is antimagic if one part has
constant degree $s\ge3$ and the other has minimum degree at least $s+1$.

For $s=2$, Beaudoire, Bentz and Picouleau~\cite[Theorems~4--9]{BBP}
proved antimagicness for all connected $(2,t)$-biregular graphs
($t\ge3$), for arbitrary components when $t$ is odd or divisible by four,
and for $t\equiv2\pmod4$ when each component has an even number of
degree-$t$ vertices. They also proved that once-subdivisions of regular
simple graphs of degree at least two are antimagic.
In this paper we show the following.

\begin{theorem}\label{thm:all}
Every $(s,t)$-biregular bipartite graph with $2\le s\le t$ is strongly antimagic.
\end{theorem}

For a nonempty graph with $s<t$, the theorem gives $\max_{x\in X}s_\ell(x)<\min_{y\in Y}s_\ell(y)$
over all components. It also covers the $(2,t)$-biregular graphs with
$t\equiv2\pmod4$ left untreated by the above results.
For $s=t$, the result follows from~\cite{Cranston}.
We treat the case $t=s+1$ with $s\ge4$ even in Section~\ref{sec:adjacent},
odd $s\ge3$ in Section~\ref{sec:odd-lower}, and the remaining even
$s\ge4$ in Section~\ref{sec:even-gap}. In Section~\ref{sec:reduction}
we deal with $s=2$ by labeling the incidences of a regular multigraph.
The empty graph is immediate; henceforth we assume the graph is nonempty.

\section{Consecutive degrees: even \texorpdfstring{$s$}{s}}\label{sec:adjacent}

\begin{proposition}\label{thm:even-adjacent}
Let $s\ge4$ be even. Every $(s,s+1)$-biregular bipartite graph is strongly antimagic. In a nonempty such graph, the degree-$(s+1)$ sums can be made consecutive, starting one above the largest degree-$s$ sum.
\end{proposition}

Write $g=s/2-1$. For a nonempty graph $G$ there is a positive integer $u$ such that
the class $X$ of degree $s$ has $(s+1)u$ vertices and the class $Y$ of degree $s+1$
has $B=su=2(g+1)u$ vertices. We construct an edge-coloring with colors
$0,1,\ldots,s$, each of which covers $Y$. We then use the block of labels
$[jB+1,(j+1)B]$ on color $j$. We label the edges of color $1$ last.

\subsection{A coloring with short paths}
By K\"onig's edge-coloring theorem, $G$ has a proper $(s+1)$-edge-coloring.
Keep two of its color classes, calling them $0$ and $2$, and erase the other colors.
Every $y\in Y$ has both colors. Each $x\in X$ has at least one of them.
The subgraph of the two retained classes consists of cycles and paths with
both ends in $X$. In each component group the vertices of $X$ that have both
colors into consecutive groups of size two or three in their order along the
component. Use a singleton on a path with exactly one such vertex. A cycle
has at least two such vertices since $G$ is simple. The grouping is possible
because every integer at least two is a sum of twos and threes.

In the graph of uncolored edges, choose a matching of color $1$ covering
$Y$, all ends of the paths, and all but at most one member of each group.
Here is the flow argument. From a source send one unit to each $y\in Y$.
Give each uncolored edge from $Y$ to $X$ capacity one. A path end must send
one unit to the sink. Each group member may send at most one unit to its
group node, and the node of a group of size $a$ must send between $a-1$
and $a$ units to the sink. The fractional value $1/(s-1)$ on each
uncolored edge is feasible: an end receives one, and a group receives
$a(s-2)/(s-1)\ge a-1$ since $a\le3\le s-1$.
By flow integrality the matching exists. Indeed, in a feasible flow
with integer balances and bounds, the edges with nonintegral values
have no vertex of degree one. Adjust the flow along a cycle of such
edges, respecting conservation and the bounds, until one more value
is integral. Repetition yields an integral flow.
The remaining uncolored graph has maximum degree $s-2$ and degree
$s-2$ at every $y$, so we may color its edges with $3,\ldots,s$.
Every color is a matching covering $Y$, and each $x$ misses exactly one color.

Let $U$ and $D$ be the sets of vertices in $X$ missing colors $1$ and $0$,
respectively. Both sets have size $u$. For each $x\in U$, draw an arc on
$Y$ from the end of its color-$0$ edge to the end of its color-$2$ edge.
These arcs form a disjoint union of directed paths of lengths one and two,
apart from isolated vertices. Indeed, consecutive arcs correspond to
consecutive members of $U$ on a component of colors $0$ and $2$.
There is at most one member of $U$ per group. Since all groups
on cycles (and on paths with at least two internal $X$-vertices)
have size at least two, no three consecutive such vertices belong
to $U$, and no cycle consists entirely of members of $U$.
For each $x\in D$, mark its color-$2$ neighbor $y_x$. These $u$ vertices
of $Y$ are distinct. Each has indegree zero in the directed paths, since
its color-$2$ edge already meets $D$.

\subsection{Ranks for the ordinary pairs}
Pair the colors $0,2$ and then $3,4$, $5,6$, up to $s-1,s$.
For each pair $(a,b)$ with $a<b$, choose a bijection $z^{ab}:Y\to[B]$. At $y$ label its color-$a$ edge $aB+z^{ab}(y)$ and its color-$b$
edge $(b+1)B+1-z^{ab}(y)$. Their sum is the constant
$C_{ab}=(a+b+1)B+1$. Write $P$ for the sum of the constants of all pairs.
Whenever $x$ has both colors and its neighbors on these edges are $y,y'$
in that order, its contribution from this pair is
\[
 C_{ab}+z^{ab}(y)-z^{ab}(y') .
\]

First label the $g$ pairs other than $(0,2)$. For each such pair draw an arc
$y\to y'$ for every $x$ that has both colors, using the indicated neighbor order.
These arcs have indegree and outdegree at most one at each vertex. Assign each
directed path, directed cycle, or isolated vertex its own consecutive block of
ranks and use them in decreasing order along that component.
Every increment $z^{ab}(y)-z^{ab}(y')$ is one, except on the closing arc of
a cycle of length $h$, where it is $1-h$. Choose that arc at a vertex $x$
outside $U\cup D$ whenever possible. If the cycle is contained in $U\cup D$,
choose it outside $U$ whenever possible. Here containment refers to the
vertices of $X$ indexing its arcs.

At $x\in U\cup D$ the total increment from these $g$ pairs is $g-d_x$,
where $d_x$ is the sum of the lengths of cycles whose closing arcs were
chosen at $x$. Consequently
\begin{equation}\label{eq:penaltyadj}
       \sum_{x\in U} d_x\le gu,\qquad
       \sum_{x\in U\cup D} d_x\le2gu .
\end{equation}
For each pair, cycles charged to $U$ use only arcs indexed by $U$, and
cycles charged to $U\cup D$ use only arcs indexed by $U\cup D$.
For a fixed color pair, distinct cycles have disjoint arc sets, giving both bounds.

\Needspace{6\baselineskip}
\subsection{Ordering the ranks on short paths}
\begin{lemma}\label{lem:adjranks}
Let $g,u\ge1$ be integers and put $B=2(g+1)u$.
Let $H$ be a directed graph on $B$ vertices whose nontrivial components
are directed paths of length one or two. Write $A$ for its set of
arcs and suppose $|A|=u$. Let $W$ consist of $u$ distinct vertices,
each either isolated or the source of a nontrivial path.
Suppose nonnegative integers $d_x$ are given for $x\in A\cup W$,
where
\[
             \sum_{x\in A}d_x\le gu,\qquad
             \sum_{x\in A\cup W}d_x\le2gu .
\]
There is a bijection $z:V(H)\to[1,B]$ and
there are distinct integers $r_y\in[1,B]$, $y\in W$, such that the
following hold.
\begin{enumerate}
\item The integers $g-d_x+z(v)-z(w)$, for $x=vw\in A$ directed
from $v$ to $w$, are distinct and belong to $[g+1,B-u]$.
\item The integers $B+g-d_y-z(y)+r_y$, for $y\in W$, are
precisely $B-u+1,\ldots,B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $b$ count the paths of length two and $p=u-b$ count all the
nontrivial paths. Give their $p$ sinks the ranks $1,\ldots,p$ in any
order. The $b$ arcs from a middle vertex to a sink form a set $A_0$,
and the remaining $p$ arcs start at path sources. Let $M$ and $T$
be the maximum penalties $d_x$ on these two sets, respectively,
using zero for an empty set. Set $J=M+T$. These two arc sets are
disjoint, so $J\le\sum_{x\in A}d_x\le gu$.

For $x=vw\in A$ define its increment to be
$v_x=z(v)-z(w)-d_x$. Give the $b$ middle vertices the ranks
$p+M+1,\ldots,u+M$ in nonincreasing order of $z(w)+d_x$ on $A_0$.
Their increments are positive and strictly increasing in this order.
Put $e=\max\{0,g-1-J\}$. Assign ranks to the $p$ sources from the
following interval of $u$ integers:
\[
                [u+J+e+1,\ 2u+J+e].
\]
Again process the arcs $x=vw$ in nonincreasing order of $z(w)+d_x$.
At each step take the next rank from the interval, skipping a rank
if the resulting increment is one of the $b$ increments already
used on $A_0$. An increment on a source arc is positive, since
$z(w)\le u+M$ and $d_x\le T$. The candidate increments increase
strictly throughout the procedure: each new candidate rank is larger
than the preceding one, and $z(w)+d_x$ never increases. Hence each
of the $b$ forbidden increments rejects at most one rank. The interval
of $p+b$ ranks therefore suffices. All $u$ increments are now distinct.
Their maximum is at most $2u+J+e-1$, since the target rank on every
arc is at least one. As $J+e=\max\{J,g-1\}\le gu$, adding $g$
gives at most $B-u$. Here we used $(g-1)(u-1)\ge0$.

Let $k$ count the isolated vertices of $W$. Give them the ranks
$2u+J+e+i$, $1\le i\le k$, in nonincreasing order of $d_y$.
The assigned ranks are all distinct and at most $3u+gu\le B$.
For $y\in W$ set $Z_y=z(y)-g+d_y$. Since every such vertex is a
source or is isolated, $z(y)\ge u+J+e+1\ge u+g$, so $Z_y\ge u$.
If $y$ is a source, then
\[
 Z_y\le2u+J+e-g+d_y\le B
\]
because $J+d_y\le2gu$ and $e\le g-1$.
For the $i$-th isolated vertex, put $Q=2gu-J\ge gu\ge u$.
The sum of all $d_y$ on $W$ is at most $Q$, so $d_y\le Q/i$.
Since $1\le i\le u\le Q$, the inequality
$i+Q/i\le Q+1$ follows from $(i-1)(Q-i)\ge0$. Thus
\[
       Z_y\le 2u+J+e+i-g+Q/i\le B+e-g+1\le B .
\]

Order the vertices of $W$ as $y_1,\ldots,y_u$ with $Z_{y_i}$
nondecreasing and set $r_{y_i}=Z_{y_i}-u+i$. These markers are
strictly increasing integers in $[1,B]$, and their stated sums are
$B-u+i$. Assign all unused ranks arbitrarily to the remaining
vertices. This gives the required bijection.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:even-adjacent}]
Use the ranks of Lemma~\ref{lem:adjranks} for the pair $(0,2)$.
Take $A$ to be the arcs indexed by $U$, and take $W=\{y_x:x\in D\}$.
Assign the loss $d_x$ to the arc indexed by $x\in U$ and to the marked vertex $y_x$ for $x\in D$. The bounds follow from~\eqref{eq:penaltyadj}. For $x\in U$, its vertex sum minus $P$ is the expression in the first part of the lemma. Hence the sums on $U$ are distinct and lie in $[P+g+1,P+B-u]$. For each $x\in D$, give its color-$1$ edge the label $B+r_{y_x}$ from the second part. Its missing complementary label from the pair $(0,2)$ is $z(y_x)$, so its sum is $P+B+r_{y_x}-z(y_x)+g-d_x$. These sums are $P+B-u+1,\ldots,P+B$; the assigned labels are distinct, since the markers are distinct and color $1$ is a matching.

Every other vertex of $X$ has one unassigned color-$1$ edge.
Order these vertices by their current partial sums and assign the remaining
ranks $r$ increasingly, using labels $B+r$. Their final sums are distinct.
If such a vertex misses color $2$, the missing complementary label is at
least $2B+1$ and the $g$ ordinary increments are at most one each.
Its sum is at most $P+g-1$. If it misses a color at least $3$, the
missing complementary label is at least $3B+1$, the increment from
$(0,2)$ is at most $B-1$, and there are $g-1$ other increments.
Its sum is at most $P+2B-(3B+1)+(B-1)+(g-1)=P+g-3$.
Thus the three sets of sums on $X$ are disjoint. At every $y\in Y$,
the sum is $P+B+r$, and each rank $r\in[1,B]$ occurs once there.
These sums are $P+B+1,\ldots,P+2B$, as required.
\end{proof}

\section{Odd \texorpdfstring{$s\ge3$}{s >= 3}}\label{sec:odd-lower}

\begin{proposition}\label{thm:oddlower}
Let $3\le s<t$, where $s$ is odd. Every $(s,t)$-biregular bipartite
graph has a strongly antimagic labeling.
\end{proposition}

\begin{proof}
Let $X$ and $Y$ be the classes of degrees $s=2q+1$ and $t$,
respectively, and put $n=|X|$ and $N=qn$. We may assume that $n>0$,
so $n\ge t$ for a simple graph.
Choose a set $F$ containing one edge at every vertex of $X$ such that
each $y\in Y$ meets either $\lfloor t/s\rfloor$ or
$\lceil t/s\rceil$ edges of $F$. To see this, send one unit from
a source to each $x\in X$, allow a flow in $[0,1]$ on each edge
from $X$ to $Y$, and give the arc from each $y$ to the sink lower
and upper bounds $\lfloor t/s\rfloor$ and $\lceil t/s\rceil$.
The value $1/s$ on each graph edge gives a feasible fractional
flow. Integral flow with these integer bounds gives $F$.
Write $h(y)=d_F(y)$, which is at least one.

At each $x\in X$, partition its $2q$ edges outside $F$ into pairs.
Each pair defines an edge between its two ends in $Y$. The resulting
loopless multigraph $H$ has $N$ edges, and $d_H(y)=t-h(y)$.
Its edges can be partitioned into oriented trails as follows. In a
component with odd-degree vertices, adjoin a new vertex joined once
to each odd-degree vertex, take an Euler circuit, and cut at the new
vertex. This gives open trails with exactly one endpoint at each
odd-degree vertex. In each remaining component with edges take an
Euler circuit.

Assign the edges of $H$ distinct ranks from $1$ to $N$. For a
nonnegative integer $b$, give the two original edges of a pair with
rank $j$ the labels $b+j$ and $b+2N+1-j$ at the tail and head,
respectively. They use $[b+1,b+2N]$. Put
$C=2b+2N+1$. Each $x$ receives the sum $qC$ from its paired edges.
At an internal visit to $y$ on a trail, traversing ranks $i,j$ in
that order gives a contribution
\begin{equation}\label{eq:oddtransition}
 C+j-i .
\end{equation}
A circuit is read cyclically. An odd-degree vertex of $H$ also
receives one unpaired label at its unique trail endpoint.

We use two orders of ranks. In the first order, use a consecutive
block for each trail. Along an open trail take increasing ranks.
On a circuit use the ranks of odd offset in its block in increasing
order, followed by those of even offset in decreasing order (offsets
start at one). All cyclic jumps then have absolute value at most two. Thus every
internal visit contributes at least $C-2$.

In the second order, suppose there are $R>0$ open trails. Give
the circuits the smallest ranks, in consecutive blocks. For the open
trails, fix an order and assign the remaining ranks in decreasing
order, first to all first edges, then to all second edges, and so on,
skipping trails that have ended. Between successive edges of a trail
the rank drops by at most $R$. Indeed, the intervening edges belong
to different trails, either later in the current round or earlier in
the next. The first edge of each open trail has rank at least
$N-R+1$. Its tail label is at least $b+N-R+1$, and every head label
is at least $b+N+1$.

First suppose $t\ge s+2$. Use the first order with $b=0$ and reserve
the labels $2N+1,\ldots,sn$ for $F$. The sums on $X$ are distinct
and have maximum $q(2N+1)+sn$, regardless of the order on $F$.
Reserve one edge of $F$ at each $y$, label the other edges of $F$
arbitrarily with distinct available labels, and assign the remaining
labels in increasing order of the partial sums on $Y$, breaking ties
arbitrarily. The final sums on $Y$ are distinct. Write $h=h(y)$. Counting the
$\lfloor(t-h)/2\rfloor$ internal visits at $y$ and its $h$ edges of $F$,
and omitting the positive endpoint label when $t-h$ is odd, gives
\[
 s_\ell(y)\ \ge\ \left\lfloor\frac{t+h}{2}\right\rfloor(2N-1)+2h
 \ \ge\ \frac{s+3}{2}(2N-1)+2 .
\]
The last bound exceeds the maximum on $X$ by
$(s-2)n-s+1>0$.

It remains to consider $t=s+1$. Here $n$ is a multiple of $s+1$.
Counting edges in $F$ gives $n/(s+1)$ vertices of $Y$ with $h=2$
and $(s-1)n/(s+1)$ with $h=1$. Precisely the latter vertices have
odd degree in $H$. Thus the number of open trails is
\[
 R=\frac{(s-1)n}{2(s+1)}=\frac{qn}{2(q+1)} .
\]
Use the second order. If $q\ge2$, then $R\ge2$. Order each circuit
by the odd and even positions as above, so every internal visit,
including those on circuits, contributes at least $C-R$. Again take
$b=0$ and finish $F$ with the same ordering of reserved edges.
For a vertex with $h=1$, the $q$ internal visits, the unpaired
label, and the edge of $F$ give a sum of at least
\[
 qC + N-(q+1)R+1+(2N+1)>qC+sn,
\]
since $N-(q+1)R=qn/2\ge n$ and $2N+n=sn$. When $h=2$, its sum
is at least $qC-qR+2(2N+1)>qC+sn$, since
$qR<qn\le(s-2)n$. This proves the claim for $q\ge2$.

Finally, let $(s,t)=(3,4)$ and write $n=4r$. There are $2r$
vertices of degree three in $H$, with one edge in $F$ each, and $r$
vertices of degree two, with two edges in $F$ each. Here $N=n$ and
$R=r$. Take $b=n$, so $C=4n+1$ and the labels available for $F$ are
$1,\ldots,4r$. By the construction of the trail partition, each circuit is a whole
component of degree-two vertices, so its length is at most $r$.
Order its block increasingly around the circuit. All jumps on
circuits and open trails now lie in $[-r,1]$. Every internal visit
contributes between $C-r$ and $C+1$. Every unpaired label is at
least $n+(n-r+1)=7r+1$.

For $1\le i\le r$, take the pair
\[
                   (r+2i-1,\ 4r+1-i).
\]
The first entries are distinct elements of $[r+1,3r-1]$, and the second
entries are distinct elements of $[3r+1,4r]$. The pair sums are $5r+i$.
Order the degree-two vertices of $H$ by nondecreasing partial sum,
breaking ties arbitrarily. Give the two edges of $F$ at the $i$-th
vertex the labels of the $i$-th pair. Their final sums are distinct and lie in
$[C+4r+1,C+6r+1]$. Each degree-three vertex of $H$ has one internal
visit and one unpaired label, hence its partial sum is at least
$(C-r)+(7r+1)=C+6r+1$. Give these vertices the remaining single
labels in increasing order of their partial sums. Their final sums
are distinct and at least $C+6r+2$. The sums on $X$ are exactly
$C+1,\ldots,C+4r$, as required.
\end{proof}

\section{Even \texorpdfstring{$s\ge4$ and $t\ge s+2$}{s >= 4 and t >= s+2}}\label{sec:even-gap}

\begin{proposition}\label{thm:even-gap}
Let $s\ge4$ be even and let $t\ge s+2$. Every $(s,t)$-biregular bipartite graph is strongly antimagic.
\end{proposition}

\begin{proof}
Let $X$ and $Y$ be the parts of degrees $s$ and $t$, respectively, and put $n=|X|$. We may suppose $n>0$. We first color the edges with $0,\ldots,s-1$ so that every vertex of $X$ sees each color once, every vertex of $Y$ sees each color at least once, and the sum $c(y)$ of the colors at $y\in Y$, counted with multiplicity, satisfies
\[
 c(y)\ge \begin{cases}
 t(s-1)/2,& t\text{ even},\\
 (t-1)(s-1)/2,& t\text{ odd}.
 \end{cases}
\]

Write $t=ps+r$, where $0\le r<s$. Split each $y\in Y$ into $p$ vertices of degree $s$, $\lfloor r/2\rfloor$ vertices of degree two, and one vertex of degree one if $r$ is odd. When $r$ is odd, the number of degree-one vertices is even, since $t|Y|=s|X|$ is even. Identify them in pairs to obtain additional vertices of degree two. Suppress all degree-two vertices just introduced. The resulting multigraph is $s$-regular, with a possible loop if two identified endpoints had the same neighbor in $X$.

Decompose this multigraph into $s/2$ two-factors. For completeness, orient an Euler circuit in each component, so that the indegree and outdegree of every vertex are both $s/2$. The bipartite multigraph on outgoing and incoming copies of the vertices, with one edge for each arc, decomposes into $s/2$ perfect matchings by Hall's theorem. The corresponding arc sets give the two-factors, including loops as cycles of length one. Expand the suppressed paths in each factor. Each expanded component is an even cycle in the bipartite graph before suppression, allowing parallel edges. For $0\le j<s/2$, alternately color the cycles of factor $j$ with $j$ and $s-1-j$. A degree-$s$ piece receives all colors and a restored degree-two piece receives colors summing to $s-1$. Undo the identifications and the splitting. Each original $y$ contained at least one degree-$s$ piece. If $t$ is odd, the single remaining incidence at $y$ has nonnegative color. This proves the stated properties.

Give color $j$ the block $[jn+1,(j+1)n]$. Let
$C=(s-1)((s-1)n+1)/2$. We use the partition of~\cite[Lemma~8]{DL}
in the following form. For $n=2a+1$, let
$b_i=i+a$ if $i\le a+1$ and $b_i=i-a-1$ otherwise, for $i\in[n]$.
The ranks $b_i$ form a permutation of $[n]$, and the sums $i+b_i$
run through $[a+2,3a+2]$. Thus $c_i=3(a+1)-i-b_i$ also forms a
permutation of $[n]$. Use the three ranks $i,b_i,c_i$ at the $i$-th
vertex in three color blocks. For even $n$, use rank one in all
three blocks at one vertex and the odd-size construction on $[2,n]$
at the other vertices. Pair the remaining $s-4$ of the first $s-1$
blocks and use complementary ranks $i,n+1-i$ in each pair.
Consequently the partial sums on $X$ are $C$ if $n$ is odd, and
$C+3/2$ except for one vertex with sum $C+3/2-3n/2$ if $n$ is even.

Reserve one edge of color $s-1$ at each $y\in Y$. Label the other edges of that color arbitrarily with the smallest available labels, and assign the remaining labels to the reserved edges in nondecreasing order of the partial sums at their endpoints in $Y$. The final sums in $Y$ are distinct. The final sums in $X$ are also distinct, since every $x$ receives one different label from the last block. If the exceptional partial sum occurs, its deficit $3n/2$ exceeds the width $n-1$ of the last block.

For the resulting labeling $\ell$ and every $x\in X$, we have
\[
 s_\ell(x)\le C+\tfrac32+sn=\tfrac12\big((s^2+1)n+s+2\big).
\]
At a vertex $y$ the lower bound $s_\ell(y)\ge n c(y)+t$ follows directly from the color blocks. If $t$ is even, then $t(s-1)\ge(s+2)(s-1)\ge s^2+1$. If $t$ is odd, then $t\ge s+3$ and $(t-1)(s-1)\ge(s+2)(s-1)\ge s^2+1$. In both cases
\[
 s_\ell(y)-s_\ell(x)\ge t-\tfrac{s+2}{2}>0.
\]
This proves the theorem.
\end{proof}

\section{The case \texorpdfstring{$s=2$}{s = 2}}\label{sec:reduction}

\begin{proposition}\label{thm:regular}
If $k\ge2$, every $(2,k)$-biregular bipartite graph is strongly antimagic.
\end{proposition}

Let $H$ be a nonempty $(2,k)$-biregular graph with parts of degrees $2$
and $k$. Suppressing each degree-two vertex on the first part gives a
loopless $k$-regular multigraph $G$; write $S(G)=H$ for its once-subdivision.
The edges of $H$ correspond bijectively to the incidences $(v,e)$ of $G$.
We label these incidences with $[2|E(G)|]$. The \emph{original sum}
at $v$ is the sum of its incidence labels, and the \emph{subdivision sum}
on $e$ is the sum of its two incidence labels. We must separate the two
families for $k>2$.

If $G$ is simple and $k=2d\ge6$, strong antimagicness follows from
Li's block construction~\cite{LiSub} (see also~\cite[Theorem~8]{BBP}).
Given an antimagic labeling $f$ of $G$~\cite{BBV,CLPZ}, orient $G$
along Euler tours and give the tail and head incidences of $e$ the
labels $f(e),m+f(e)$, where $m=|E(G)|$. Original sums are
$dm+s_f(v)>3m$ and subdivision sums are $m+2f(e)\le3m$.
Here we allow parallel edges and treat all values of $k\ge3$.

\subsection{Cubic cores}\label{sec:cubic}
\begin{lemma}\label{lem:cubic}
Let $G$ be a loopless cubic multigraph on $n\ge2$ vertices. Then $S(G)$ has a strongly antimagic labeling with original sums exactly $4n+2,\ldots,5n+1$ and subdivision sums at most $4n$.
\end{lemma}

\begin{proof}
Write $n=2s$. A maximum matching $M$ leaves $2r$ vertices uncovered, where $r=s-|M|$. By Shannon's edge-coloring theorem~\cite{Shannon}, the $3s$ edges of $G$ can be partitioned into four matchings. Hence $|M|\ge 3s/4$ and
\begin{equation}\label{eq:matching-room}
                         4r\le s .
\end{equation}

Mark one incidence at each vertex, choosing the matching edge at a covered vertex and an arbitrary incident edge elsewhere. Pair the two unmarked incidences at each vertex. Following these pairs partitions the edges into open trails with marked end incidences and closed trails without marked incidences. Each edge of $M$ is a one-edge trail. The uncovered vertices are independent, and a marked incidence at a covered vertex belongs to $M$. Thus all other open trails have length at least two and join two uncovered vertices. There are $r$ such trails. Orient them from $u_i$ to $v_i$ for $1\le i\le r$, and orient each closed trail along its traversal. At every internal visit call the incoming unmarked incidence $\mathsf H$ and the outgoing unmarked incidence $\mathsf L$. Every vertex now has one marked incidence, one $\mathsf H$ and one $\mathsf L$.

Let $p_i$ be the vertex after $u_i$ and $q_i$ the vertex before $v_i$ on trail $i$. Both are covered by $M$, and the vertices $p_i$ are distinct since a vertex has only one $\mathsf H$. On a trail of length two one has $p_i=q_i$. For the assignment of labels, temporarily pair the two marked end incidences at $u_i,v_i$, and pair the $\mathsf H$ at $p_i$ with the $\mathsf L$ at $q_i$. Keep the two incidences of every other edge paired as in $G$. We now have $s$ pairs of marked incidences and $n$ pairs of type $\mathsf{HL}$. This pairing is only a partition of incidences, so it also applies when $p_i=q_i$.

Give the $s$ marked pairs distinct indices $1,\ldots,s$. A pair of index $j$ receives ranks $2j-1,2j$ at its ends. Write $a(w)$ for the rank of the marked incidence at $w$. We choose these ranks so that
\begin{equation}\label{eq:cubic-gaps}
 d_i=a(p_i)-a(u_i)\quad (1\le i\le r)
 \quad\text{are distinct positive multiples of four.}
\end{equation}
If $r=0$, all choices work. Otherwise, let $t\le r$ be the number of matching edges containing a vertex $p_i$. Give these edges the distinct odd indices $2r+1,2r+3,\ldots,2r+2t-1$, which are at most $s$ by~\eqref{eq:matching-room}. Order the trails by nondecreasing index $T_i$ of the matching edge at $p_i$. Give the temporary marked pair $u_i,v_i$ index $J_i=2(r-i)+1$. After choosing either order of the ranks on each matching edge, give $u_i$ the same position in its pair (smaller or larger) as $p_i$ has in its pair. Assign the remaining indices and ranks arbitrarily. Then $d_i=2(T_i-J_i)>0$ is divisible by four and $d_{i+1}-d_i\ge4$.

Give the marked incidence at $w$ label $n+a(w)$ and the $\mathsf H$ at $w$ label $3n+1-a(w)$. Give the $\mathsf L$ temporarily or originally paired with this $\mathsf H$ label $n+1-a(w)$. The labels on $\mathsf L$, marked, and $\mathsf H$ incidences use respectively $[1,n]$, $[n+1,2n]$, and $[2n+1,3n]$. At each original vertex the marked and $\mathsf H$ labels sum to $4n+1$, so its full sum is $4n+1$ plus its $\mathsf L$ label. This gives exactly the asserted interval of original sums.

Return to the pairs of incidences belonging to the edges of $G$. The resulting subdivision sums are given below.
\[
\begin{array}{lll}
\text{unchanged }\mathsf{HL} &4n+2-2a(w)&\text{even, in }[2n+2,4n],\\
\text{matching edge of index }j &2n+4j-1&3\pmod4,\\
\text{first edge of trail }i &4n+1-d_i&1\pmod4,\\
\text{last edge of trail }i &2n+1-d_i+\varepsilon_i&\text{even, at most }2n-2,
\end{array}
\]
where $\varepsilon_i=a(v_i)-a(u_i)\in\{-1,1\}$. Here $n$ is even. The rows have disjoint sets of values. Within the last row the possible corrections differ by at most two, whereas distinct $d_i$ differ by at least four. In the other three rows distinctness follows from the distinct ranks, indices, or gaps. Every listed sum is at most $4n$. This proves both degree ordering and global distinctness.
\end{proof}

\subsection{Even regular cores}\label{sec:even}

\begin{lemma}\label{lem:constant}
Let $F$ be a loopless two-regular multigraph on $n$ vertices. The incidences of $F$ can be labeled bijectively with $[2n]$ so that the two labels at each vertex sum to $2n+1$, and the two labels on each edge give distinct sums as the edge varies.
\end{lemma}

\begin{proof}
For each cycle of $F$ form a cycle whose vertices correspond to its edge occurrences and whose edges correspond to its vertices, joining the two occurrences incident there. A two-cycle of $F$ gives two parallel edges in the new cycle. Denote the resulting union of cycles by $T$.

We first give the edges of $T$ distinct ranks $1,\ldots,n$ and orient them so that the signed vertex sums, incoming minus outgoing, are distinct when the weight of rank $j$ is $j-\tfrac12$. We treat the odd cycles first. Suppose their number is $s\ge2$ and set $p=\lfloor s/2\rfloor$. Apply the construction in the proof of Li, Song, Wang, Yang and Zhang~\cite[Theorem~2.1, pp.~48--49]{LSWYZ} to this union of odd cycles. With integer weights $j$, it gives distinct signed sums. Each odd cycle has one vertex with one edge entering and one leaving. The sums at these vertices are $-p,\ldots,-1,1,\ldots,s-p$. The bounds proved there give sums at most $-p-2$ at sources and at least $p+3$ at sinks. Indeed, for the last $s-p$ cycles the lower bound on the absolute value is $2N_p+3$, where $N_p$ is the total length of the first $p$ cycles. Replacing $j$ by $j-\tfrac12$ preserves each mixed sum, increases each source sum by one, and decreases each sink sum by one. The new source sums are at most $-p-1$ and the new sink sums at
least $p+2$. Since $s-p\le p+1$, these cannot meet any mixed sum;
distinctness within each of the other two groups is preserved.

If $s=1$, use the consecutive ranks $1,\ldots,L$ cyclically on the odd cycle of length $L$. Orient it with alternating sources and sinks except at the vertex between ranks $1$ and $2$, where one edge enters and one leaves. The latter sum has absolute value one. All other absolute sums are the sums of the adjacent ranks minus one. These are distinct: the wraparound rank sum $L+1$ is even, and the other adjacent rank sums are distinct odd numbers. All their shifted values exceed one. If $s=0$, begin with no ranks assigned.

Append the even cycles one at a time. With $b$ ranks used, orient an even cycle of length $L\ge4$ with alternating sources and sinks. Use, in cyclic order, the ranks obtained by adding $b$ to $1,2,\ldots,L-2,L,L-1$. The adjacent local rank sums are $3,5,\ldots,2L-5$ together with $2L-2,2L-1,L$ and are distinct. Every shifted absolute sum on this cycle is at least $2b+2$, while no earlier absolute sum exceeds $2b-2$ when $b>0$. For a two-cycle, direct both parallel edges the same way and use ranks $b+1,b+2$. The two signed sums are $\pm(2b+2)$. This proves the assertion for $T$.

An edge of rank $j$ in $T$ corresponds to a vertex of $F$. Give its two incidences the labels $n+1-j$ at the tail in $T$ and $n+j$ at the head. These labels exhaust $[2n]$ and each such pair sums to $2n+1$. An edge of $F$ corresponds to a vertex of $T$, where the two labels now sum to $2n+1$ plus the signed sum just constructed. These edge sums are therefore distinct.
\end{proof}

\begin{lemma}\label{lem:perm}
Let $\pi$ be a fixed-point-free permutation of a set $V$ of size $n\ge3$. There are bijections $x,y:V\to[n]$ such that both maps
\[
 v\longmapsto x(v)+y(v)
 \qquad\text{and}\qquad
 v\longmapsto x(v)+y(\pi(v))
\]
are injective.
\end{lemma}

\begin{proof}
Partition the cycles of $\pi$ into blocks. In a block of size $b$, first use local ranks $1,\ldots,b$. If $a$ vertices belong to preceding blocks, add $a$ to both ranks at each vertex of this block. Each of the two sums then belongs to $[2a+2,2a+2b]$, so distinct blocks can be treated independently.

For a cycle of length $L\ge3$, take $x=y$. On an odd cycle use the ranks $1,2,\ldots,L$ in cyclic order. The second map gives the odd values $3,5,\ldots,2L-1$ and the even value $L+1$. On an even cycle use the cyclic order $1,2,\ldots,L-2,L,L-1$. The second map gives $3,5,\ldots,2L-5$ together with $2L-2,2L-1,L$. In both cases the first map gives twice the ranks.

Two or more transpositions can be grouped into blocks of two or three transpositions. For these blocks, take $x(i)=i$ and use the following choices, where each tuple is indexed by $i$ in increasing order.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
$\pi$ & $y$ & $i+y(i)$ & $i+y(\pi(i))$ \\
\midrule
$(12)(34)$      & $(1,3,4,2)$     & $(2,5,7,6)$       & $(4,3,5,8)$ \\
$(12)(34)(56)$  & $(1,3,5,2,4,6)$ & $(2,5,8,6,9,12)$  & $(4,3,5,9,11,10)$ \\
\bottomrule
\end{tabular}
\end{center}

If there is just one transposition, the remaining vertices include a longer cycle. Put the transposition and one such cycle in a block of size $b\ge5$, and write $\pi=(1\,2)(3\,4\,\cdots\,b)$ on this block. Take $x(i)=i$. For even $b$, use $y=(3,1,2,4,\ldots,b)$. The first sum list has entries $4,3,5$ followed by the even numbers $8,10,\ldots,2b$. The second has $2$, the odd numbers $5,7,\ldots,2b-1$, and $b+2$. For odd $b$, use $y=(1,3,5,2,4,6,\ldots,b)$. The first list has entries $2,5,8,6,9$ followed by the even numbers $12,14,\ldots,2b$. The second has $4,3,5,8$, the odd numbers $11,13,\ldots,2b-1$, and $b+5$. In the odd case both indicated progressions are empty when $b=5$. Each list has distinct entries, so this completes the construction.
\end{proof}

\begin{proposition}\label{prop:even}
If $G$ is a nonempty loopless $k$-regular multigraph with $k\ge4$ even, then $S(G)$ is strongly antimagic.
\end{proposition}

\begin{proof}
Write $k=2d$ and $n=|V(G)|$. If $n=2$, all $k$ edges of $G$ are parallel. Use incidence pairs $(2i-1,2i)$, $1\le i\le k$, with the first label always at the same vertex, as in~\cite[Lemma~1]{BBP}. The original sums are $k^2$ and $k(k+1)$. The subdivision sums are $4i-1$ and are at most $4k-1<k^2$ for $k\ge4$. Assume henceforth that $n\ge3$.

Orient an Euler tour in each component of $G$. The resulting orientation has indegree and outdegree $d$ at every vertex. Form a bipartite multigraph on a left and a right copy of $V(G)$, using an edge from the left copy of $u$ to the right copy of $v$ for each arc $u\to v$. This bipartite multigraph is $d$-regular, so it decomposes into $d$ perfect matchings by successive applications of Hall's theorem. Correspondingly $G$ decomposes into spanning directed two-factors $F_1,\ldots,F_d$, which may contain directed two-cycles.

For $1\le j<d$, apply Lemma~\ref{lem:constant} to $F_j$ and add $2(j-1)n$ to every label. The contribution of $F_j$ at an original vertex is the constant $(4j-2)n+1$. Its subdivision sums are distinct and lie between $(4j-4)n+3$ and $4jn-1$. These intervals are disjoint for different $j$.

Let $\pi$ be the successor permutation in $F_d$. There are no fixed points, so Lemma~\ref{lem:perm} gives bijections $x,y$ on $V(G)$ with values in $[n]$. Label the arc $v\to \pi(v)$ at its tail and head, respectively, by
\[
               (2d-2)n+x(v),\qquad (2d-1)n+y(\pi(v)).
\]
This uses the last $2n$ labels. The contribution at an original vertex $v$ is $(4d-3)n+x(v)+y(v)$, while the subdivision sum on the arc from $v$ is $(4d-3)n+x(v)+y(\pi(v))$. The lemma gives distinctness in each family. The last subdivision sums are in $[(4d-3)n+2,(4d-1)n]$, above the subdivision sums on all earlier factors.

Finally, every original sum is at least
\[
  \sum_{j=1}^{d-1}\bigl((4j-2)n+1\bigr)+(4d-3)n+2
       =(2d^2-1)n+d+1 .
\]
This exceeds $(4d-1)n$ by $2d(d-2)n+d+1>0$. At $d=2$ the bounds read $7n+3$ for the minimum original sum and $7n$ for the maximum subdivision sum. The labeling is strongly antimagic across all components.
\end{proof}

\subsection{Odd regular cores of degree at least five}\label{sec:odd}

Let $G$ be a loopless $k$-regular multigraph with $k\ge5$ odd, and let
$m=|E(G)|>0$. Chang, Chang and Pan~\cite{CCP} recently used constant
internal contributions and distinct endpoint contributions to treat
twice-subdivisions. For the once-subdivision we use trails and a switch
between odd trails in different components.

A trail has no repeated edge occurrence, but its vertices may repeat. Endpoint occurrences are counted separately, so a closed trail contributes two endpoint occurrences at its common endpoint.

\begin{lemma}\label{lem:trails}
In a connected loopless multigraph whose degrees are all odd and at least three, there is a trail partition with exactly one endpoint occurrence at each vertex. If the number of edges is even, all trails can be made even. If it is odd, exactly one trail is odd. The odd trail, if present, can be chosen to have length at least three.
\end{lemma}

\begin{proof}
First suppose a connected multigraph has even size. Orient its edges arbitrarily and root a spanning tree. Work from leaves towards the root, reversing a parent edge whenever the current indegree of the child is odd. Every indegree is then even, including the root indegree because their sum is even. Pairing the incoming edges at each vertex partitions the edges into two-edge trails.

If the number of edges is odd, delete a nonbridge edge, which exists because the minimum degree is at least three. Apply the preceding construction to the remaining connected graph and restore the deleted edge as a singleton trail. In both cases the number of endpoints at each vertex is odd, since the degree is odd and each internal visit accounts for two incidences. Whenever a vertex has at least three endpoint occurrences, two
belong to distinct trails. Join those trails there, reversing one
or both if necessary. Since the trails are edge-disjoint, the result
is a trail. This reduces the endpoint count by two and preserves the
number of odd trails (zero or one). Continue until each vertex has
one endpoint occurrence.

For the last assertion, assume that the sole odd trail is the single edge $uv$. Form an auxiliary digraph with arcs from the middle vertex of each two-edge trail to each of its two endpoints. Its indegrees are at most one, since every vertex is a trail endpoint exactly once. If no vertex reachable from $\{u,v\}$ is internal to an even trail of length at least four, every reachable vertex has at least two outgoing arcs: its degree is at least three, so it has an internal visit, necessarily as the middle of a two-edge trail. All arcs from the reachable set stay inside, contradicting the indegree bound.

Follow a shortest path in this auxiliary digraph to a vertex $w$ internal to a longer even trail. A step follows an arc from $z$ to $b$ arising from a trail $a z b$. If the current singleton is $zz'$, replace $a z b$ and $zz'$ by $a z z'$ and the singleton $zb$. The new singleton has endpoint $b$, and the operation can be continued there. The middle vertices along the path are distinct, so no subsequent two-edge trail was changed in an earlier step. The longer trail at $w$ is unchanged. Split it at the chosen occurrence of $w$ and append the singleton to one of the two pieces. If both pieces have even length, appending to either creates an odd trail of length at least three. If both pieces have odd length, leave the longer piece unchanged and append to the shorter piece, making the latter even. The longer piece has length at least three. The endpoint counts remain unchanged.
\end{proof}

\begin{proposition}\label{prop:odd}
If $G$ is a nonempty loopless $k$-regular multigraph with $k\ge5$ odd, then $S(G)$ is strongly antimagic.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:trails} in each component and direct each trail along its traversal. Pair the odd trails, leaving one unpaired if $m$ is odd, and let $r$ be the number of pairs. There is at most one odd trail in each component, so paired trails lie in different components. For each pair $T,U$, cut $T$ after its second edge and $U$ after its first edge, exchange the heads of these two edges, and exchange the suffixes after them. The two resulting trails are even: the new lengths are $2+(|U|-1)$ and $1+(|T|-2)$. The exchanged edges occur at local positions two and one, respectively. All original degrees and the multiset of endpoint occurrences are preserved. No exchanged edge is a loop, since its ends come from different components of $G$.

Let $P_i$ be the new trail of pair $i$ marked at local position two and $Q_i$ the one marked at position one. List the unpaired odd trail first if it exists, then the unchanged even trails, then
\[
        P_1,\ldots,P_r,\ Q_r,\ldots,Q_1.
\]
For pair $i$ let $p_i$ and $q_i$ be the global positions of its two marked edges. Then $p_i<q_i$. As $i$ increases, $p_i$ increases by at least two and $q_i$ decreases by at least two, because each list of marked positions has constant parity. Consequently
\begin{equation}\label{eq:gaps}
 D_i=q_i-p_i\ge1\quad(1\le i\le r),\qquad D_i-D_{i+1}\ge4\quad(1\le i<r).
\end{equation}

For a global position $p$, use rank
\[
 \rho(p)=
 \begin{cases}
 m-(p-1)/2,&p\text{ odd},\\
 p/2,&p\text{ even}.
 \end{cases}
\]
Give the directed edge at $p$ the tail--head labels $(2\rho(p),2\rho(p)-1)$ at odd positions and $(2\rho(p)-1,2\rho(p))$ at even positions. If $m$ is odd, complement every label, replacing $\ell$ by $2m+1-\ell$. The labels are exactly $[2m]$. Set $B=m$ if $m$ is even and $B=m+1$ otherwise. Consecutive edge positions at each internal visit contribute $2B$, by the rank formula. Each original vertex $v$ therefore has sum
\begin{equation}\label{eq:cores}
 B(k-1)+\lambda(v),
\end{equation}
where $\lambda(v)$ is its unique endpoint label. The endpoint labels are distinct members of $[2m]$. Since $k\ge5$, the original sums are pairwise distinct and at least $4B+1$. The unmodified subdivision sums are distinct and congruent to $3\pmod4$, also after complementation.

Restore the two original edges in each pair by exchanging the \emph{association} of the two head labels to the tail labels. Each incidence label stays at the same original vertex, so all sums in \eqref{eq:cores} are unchanged. The marked edges occupy opposite global parities. Their head labels have opposite parities, so restoring forms one even--even pair and one odd--odd pair. If the two actual label pairs before restoration have ranks $a,b$ (the pair of rank $j$ is $\{2j-1,2j\}$), the two restored sums are $2(a+b)-2$ and $2(a+b)$.

When $m$ is even, $p_i$ is even and $q_i$ odd, so $2(a+b)=2m+1-D_i$. When $m$ is odd, the initial unpaired trail switches these parities, and complementation replaces each rank $j$ by $m+1-j$. It follows that $2(a+b)=2m+3-D_i$. In either case the restored subdivision sums are
\[
                 2B-1-D_i,\qquad 2B+1-D_i.
\]
They are even, at most $2B$, and pairwise distinct by \eqref{eq:gaps}. They differ from every unmodified subdivision sum. Finally, no subdivision sum exceeds $4m-1$, the sum of the largest two distinct labels. This is smaller than $4B+1$, so the labeling is strongly antimagic.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:regular}]
The empty graph is immediate. For $k=2$, Cranston's theorem~\cite{Cranston} gives an antimagic labeling, which is strongly antimagic because all vertices have the same degree. For $k\ge3$, take the loopless $k$-regular core $G$ from Section~\ref{sec:reduction}. Apply Lemma~\ref{lem:cubic} when $k=3$, Proposition~\ref{prop:even} when $k$ is even, and Proposition~\ref{prop:odd} when $k\ge5$ is odd.
\end{proof}

Theorem~\ref{thm:all} follows from
Propositions~\ref{thm:even-adjacent}, \ref{thm:oddlower},
\ref{thm:even-gap} and~\ref{thm:regular} together with Cranston's
theorem~\cite{Cranston}.

\section*{Declaration of competing interest}
The author declares no competing interests.

\section*{Data availability}
No datasets were generated or analyzed in this study.

\section*{Declaration of generative AI and AI-assisted technologies}
ChatGPT (OpenAI) was used for proof exploration and language editing.
The author takes full responsibility for the content of this article.


\begin{thebibliography}{99}
\raggedright

\bibitem{BBP}
G. Beaudoire, C. Bentz, and C. Picouleau, Antimagic labellings of $(k,2)$-bipartite biregular graphs, \href{https://arxiv.org/abs/2408.11931v3}{arXiv:2408.11931}, version 3 (2026).

\bibitem{BBV}
K. B\'{e}rczi, A. Bern\'{a}th, and M. Vizer, Regular graphs are antimagic, \emph{Electron. J. Combin.} \textbf{22} (2015), \#P3.34 (with corrigendum, 2019).

\bibitem{CCLP}
F.-H. Chang, P. Chin, W.-T. Li, and Z. Pan, The strongly antimagic labelings of double spiders, \emph{Indian J. Discrete Math.} \textbf{6} (2020), 43--68.

\bibitem{CCP}
F.-H. Chang, T.-D. Chang, and Z. Pan, Every 2-subdivision of a cubic graph is antimagic, \href{https://arxiv.org/abs/2608.11723}{arXiv:2608.11723} (2026).

\bibitem{CLPZ}
F.-H. Chang, Y.-C. Liang, Z. Pan, and X. Zhu, Antimagic labeling of regular graphs, \emph{J. Graph Theory} \textbf{82} (2016), 339--349.

\bibitem{Cranston}
D. W. Cranston, Regular bipartite graphs are antimagic, \emph{J. Graph Theory} \textbf{60} (2009), 173--182.

\bibitem{Deng}
K. Deng, Beyond biregular: antimagicness of uni-regular bipartite graphs, \emph{Discrete Math.} \textbf{349} (2026), Article 115208.

\bibitem{DL}
K. C. Deng and Y. F. Li, Antimagic labeling of some biregular bipartite graphs, \emph{Discuss. Math. Graph Theory} \textbf{42} (2022), 1205--1218.

\bibitem{HR}
N. Hartsfield and G. Ringel, \emph{Pearls in Graph Theory: A Comprehensive Introduction}, Academic Press, Boston, 1990.

\bibitem{LSWYZ}
T. Li, Z.-X. Song, G. Wang, D. Yang, and C.-Q. Zhang, Antimagic orientations of even regular graphs, \emph{J. Graph Theory} \textbf{90} (2019), 46--53.

\bibitem{LiSub}
W.-T. Li, Antimagic labeling for subdivisions of graphs, \emph{Discrete Appl. Math.} \textbf{363} (2025), 215--223.

\bibitem{Shannon}
C. E. Shannon, A theorem on coloring the lines of a network, \emph{J. Math. Phys.} \textbf{28} (1949), 148--152.

\bibitem{Yu}
X. Yu, Antimagic labeling of biregular bipartite graphs, \emph{Discrete Appl. Math.} \textbf{327} (2023), 47--59.

\end{thebibliography}
\end{document}